\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,amsmath,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\title[Explicit exponents for the $5x\pm1$ and $7x\pm1$ backward trees]{Explicit lower bounds for the backward trees of the $5x\pm1$ and $7x\pm1$ maps}
\author{Tsz Nok Chan}
\address{Undergraduate student, The Hong Kong University of Science and Technology (HKUST), Hong Kong}
\email{tnchanai@connect.ust.hk}
\date{Draft of 31 December 2026}

\begin{document}

\begin{abstract}
For an odd integer $q\ge3$ consider the map $T_q(y)=(qy+1)/2^{v_2(qy+1)}$ on positive odd integers, and let $\pi_{q,b}(X)$ count the odd $y\le X$ whose orbit contains $b$. For $q=5$ Kontorovich and Lagarias proved that $\pi_{5,b}(X)\ge X^{c_1}$ for some positive constant $c_1$ that they did not determine. We prove explicit exponents: $\pi_{5,b}(X)\ge X^{0.4769}$ and $\pi_{7,b}(X)\ge X^{0.2845}$ for all large $X$ and every $b$ that has a preimage at all. The same bounds hold for the maps $(qy-1)/2^{v_2(qy-1)}$. The proof combines a weighted count of preimages, a lower bound for its growth rate computed with directed rounding on residue classes modulo $5^{10}$ and $7^8$, and an iteration argument that turns a growth rate into a count of small integers. The random-model prediction is about $X^{0.65}$ for $q=5$, so the bound is not sharp. Nothing here bears on the Collatz conjecture or on the cycles of these maps.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Background}
For odd $q\ge3$ and a positive odd integer $y$ let
\[
T_q(y)=\frac{qy+1}{2^{a(y)}},\qquad a(y)=v_2(qy+1),
\]
the accelerated $qx+1$ map on odd numbers. For $q=3$ this is the Syracuse form of the Collatz map. For a positive odd $b$ let
\[
\pi_{q,b}(X)=\#\{y\le X\text{ odd}:\ T_q^n(y)=b\text{ for some }n\ge0\}.
\]
For $q=3$ there is a long line of explicit lower bounds $\pi_{3,b}(X)\ge X^{\gamma}$: Krasikov's inequalities gave $\gamma=0.43$~\cite{Krasikov}; the tree-search and Krasikov-inequality methods of Applegate and Lagarias gave $0.643$ and $0.81$~\cite{AL1,AL2}; Krasikov and Lagarias reached $0.84$~\cite{KrL}; and recent computer-assisted work has gone further~\cite{Mazur}.

For $q\ge5$ almost every orbit is expected to grow, so the backward tree of $b$ should be thin. Kontorovich and Lagarias~\cite{KL} predict, from stochastic models, that $\pi_{5,1}(X)=X^{\eta_5+o(1)}$ with $\eta_5\approx0.6505$, and they prove~\cite[Theorem~7.6]{KL} that there is a positive constant $c_1$ with $\pi_{5,b}(X)\ge X^{c_1}$ for every $b\not\equiv0\pmod 5$ and all large $X$. They write that they have not determined $c_1$. Volkov~\cite{Volkov} likewise remarks that such a power lower bound can be proved. We have not found an explicit value in the literature for any $q\ge5$; see Section~\ref{sec:lit}.

\subsection{Results}
Call a positive odd $b$ \emph{live} (for $T_q$) if $b$ has at least one preimage, that is, $2^ab\equiv1\pmod q$ for some $a\ge1$. For $q=5$ this means $5\nmid b$, since $2$ is a primitive root modulo $5$. For $q=7$ it means $b\equiv1,2,4\pmod 7$. If $b$ is not live then $\pi_{q,b}(X)=1$.

\begin{theorem}\label{thm:main}
For every live $b$ and every $\varepsilon>0$, for all sufficiently large $X$,
\[
\pi_{5,b}(X)\ge X^{0.4769-\varepsilon},\qquad \pi_{7,b}(X)\ge X^{0.2845-\varepsilon}.
\]
\end{theorem}

The constants are $-\log_2w$ for $w=0.7185$ and $w=0.821$, rounded down (Table~\ref{tab:runs}). The same holds for the ``minus'' maps $T^-_q(y)=(qy-1)/2^{v_2(qy-1)}$:

\begin{theorem}\label{thm:minus}
Let $\pi^-_{q,b}(X)$ be the analogous count for $T^-_q$. Call $b$ live for $T_q^-$ if $2^ab\equiv-1\pmod q$ for some $a$. If $b$ is live and either is not periodic under $T^-_q$ or has a live preimage that is not periodic, then $\pi^-_{5,b}(X)\ge X^{0.4769-\varepsilon}$ and $\pi^-_{7,b}(X)\ge X^{0.2845-\varepsilon}$ for all large $X$.
\end{theorem}

\begin{example}
Under $T_5$, $1\mapsto3\mapsto1$ (since $5+1=6=2\cdot3$ and $15+1=16$), so $\{1,3\}$ is a cycle. The preimages of $3$ are $(2^a\cdot3-1)/5$ for $a\equiv1\pmod4$: $a=1$ gives $1$, $a=5$ gives $19$, $a=9$ gives $307$. Theorem~\ref{thm:main} says that at least $X^{0.4769-\varepsilon}$ odd numbers up to $X$ fall into this cycle. The stochastic models of~\cite{KL} predict about $X^{0.65}$.
\end{example}

\subsection{Method}
The proof has three steps, and only the second uses a computer.
\begin{enumerate}
\item A weight $0<w<1$ turns the backward tree into a function $D_n(x)$ on the $q$-adic integers that depends only on $x$ modulo $q^n$, and that counts depth-$n$ preimages $y$ of $b$ with weight $w^{J-n}$, where $J$ is the total number of halvings (Section~\ref{sec:weights}).
\item Working with residues modulo $q^R$ and taking, at each step, the smallest of the $q$ possible lifts, we obtain a monotone operator whose iterates bound $D_n$ from below. A computation with downward rounding shows that these lower bounds grow at least like $r^n$, uniformly in the residue class (Section~\ref{sec:tables}).
\item An iteration argument (Theorem~\ref{thm:relay}) shows that whenever $r>(2/q)^f$ with $f=-\log_2w$, the tree of every live $b$ contains $X^{f-o(1)}$ integers up to $X$. Many preimages with few extra halvings are small, because a preimage at depth $n$ with $J$ halvings is at most $2^Jb/q^n$. A potential function shows that the count grows faster than the size (Section~\ref{sec:relay}).
\end{enumerate}
The condition $r>(2/q)^f$ becomes harder to meet as $f$ grows. If the lower bound $r$ were replaced by the average growth rate $1/(q(1-w))$, the condition would read $(2^f-1)q^{1-f}<1$. Its threshold is $0.6509$ for $q=5$ and $0.3735$ for $q=7$, close to the predictions of~\cite{KL}. Our exponents are lower because the worst residue class grows more slowly than the average.

\subsection{What this paper does not do}
The bounds say that backward trees are not too thin. They say nothing about cycles or divergent orbits of $T_q$, and nothing about the Collatz conjecture. The method also gives exponents for $q=3$ (about $0.886$), but these are weaker than the best known~\cite{Mazur}, and we do not pursue them.

\section{Weighted backward functions}\label{sec:weights}

Fix odd $q\ge3$ and $0<w<1$. Let $\Z_q$ be the $q$-adic integers.

\begin{definition}
Define $D_n:\Z_q\to[0,\infty)$ by $D_0\equiv1$ and
\begin{equation}\label{eq:D}
D_{n+1}(x)=\sum_{\substack{a\ge1\\ q\,\mid\,2^ax-1}}w^{a-1}\,D_n\Bigl(\frac{2^ax-1}{q}\Bigr).
\end{equation}
\end{definition}

The admissible $a$ form one residue class modulo $d=\operatorname{ord}_q(2)$, or none, so the sum converges, $D_n\le(1-w^d)^{-n}$, and $D_n(x)$ depends only on $x\bmod q^n$, by induction on $n$. A residue $x\bmod q$ is \emph{live} if some $a$ is admissible. If $x$ is not live then $D_{n}(x)=0$ for $n\ge1$.

For a positive odd $y$ with $T_q^n(y)=b$ write $J_n(y)=\sum_{i<n}a(T_q^iy)$ and $s_n(y)=J_n(y)-n\ge0$.

\begin{lemma}[Integer reading]\label{lem:reading}
For a positive odd integer $b$ and $m,n\ge0$,
\[
D_{m+n}(b)=\sum_{\substack{y\text{ odd},\ y\ge1\\ T_q^m(y)=b}}w^{s_m(y)}\,D_n(y).
\]
In particular $D_n(b)=\sum_{T_q^n(y)=b}w^{s_n(y)}$.
\end{lemma}

\begin{proof}
The positive odd $y$ with $T_q(y)=b$ and $a(y)=a$ are exactly the numbers $(2^ab-1)/q$ for admissible $a$: such a number is a positive integer, it is odd because $2^ab-1$ is odd, and $qy+1=2^ab$ with $b$ odd, so $a(y)=a$. Hence $D_{n+1}(b)=\sum_{T_q(y)=b}w^{a(y)-1}D_n(y)$, which is the case $m=1$. The general case follows by induction on $m$.
\end{proof}

\begin{lemma}[Size]\label{lem:size}
If $T_q^n(y)=b$ then $y<2^{J_n(y)}b/q^n$ for $n\ge1$.
\end{lemma}

\begin{proof}
Write $y_0=b$ and $y_k$ for the preimage at depth $k$ on the path. Then $qy_k=2^{a_k}y_{k-1}-1<2^{a_k}y_{k-1}$. Multiply over $k$.
\end{proof}

\section{Lower tables}\label{sec:tables}

Fix $R\ge2$. For $n\le R$ the values $D_n(x)$, $x\in\Z/q^n\Z$, can be computed from~\eqref{eq:D}. For $n>R$ we keep only residues modulo $q^R$. If $x\bmod q^R$ is known, then $(2^ax-1)/q$ is known only modulo $q^{R-1}$, and it has $q$ lifts modulo $q^R$. This motivates the following operator on functions $L:\Z/q^R\Z\to[0,\infty)$:
\[
(\mathcal{T}L)(x)=\sum_{\substack{a\ge1\\ q\mid 2^ax-1}}w^{a-1}\min\Bigl\{L(y'):\ y'\equiv\tfrac{2^ax-1}{q}\pmod{q^{R-1}}\Bigr\}.
\]

\begin{lemma}\label{lem:Tmin}
$\mathcal T$ is monotone and positively homogeneous. If $L(x\bmod q^R)\le D_n(x)$ for all $x\in\Z_q$, then $(\mathcal TL)(x\bmod q^R)\le D_{n+1}(x)$ for all $x$.
\end{lemma}

\begin{proof}
The first statement is clear. For the second, each term of~\eqref{eq:D} is at least the corresponding term of $\mathcal TL$, since $(2^ax-1)/q$ is one of the lifts.
\end{proof}

\begin{proposition}\label{prop:rate}
Let $L_1\ge R$ and let $\tilde A:\Z/q^R\Z\to[0,\infty)$ satisfy $\tilde A(x\bmod q^R)\le D_{L_1}(x)$ for all $x$, with $\tilde A>0$ on every live class. If $\mathcal T^{10}\tilde A\ge\rho\tilde A$ on every live class, then
\[
D_{L_1+10m}(x)\ge\rho^m\min_{\text{live}}\tilde A\qquad\text{for all }m\ge0\text{ and all live }x\in\Z_q.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:Tmin} and induction, $D_{L_1+10m}\ge\mathcal T^{10m}\tilde A$ pointwise. By monotonicity and homogeneity, $\mathcal T^{10m}\tilde A\ge\rho^m\tilde A$ on live classes, and $\tilde A\ge\min_{\text{live}}\tilde A$ there.
\end{proof}

\begin{remark}
In the computation $A$ and $\mathcal{T}^{10}A$ are computed with every floating-point operation rounded towards $-\infty$, and the infinite sum over $a$ is truncated at $a<200$, which only drops nonnegative terms. The computed values $\tilde A\le A$ and $\widetilde{\mathcal T^{10}\tilde A}\le\mathcal T^{10}\tilde A$ are therefore lower bounds, and the printed $\rho=\min\widetilde{\mathcal T^{10}\tilde A}/\tilde A$ (rounded down) satisfies $\mathcal{T}^{10}\tilde A\ge\rho\tilde A$. We take $\tilde A$ to be the computed $\mathcal T^{L_1-R}D_R$; it satisfies the hypothesis of Proposition~\ref{prop:rate} by Lemma~\ref{lem:Tmin}, and the program checks that it is positive on every live class.
\end{remark}

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccccccc@{}}
\toprule
$q$ & $w$ & $R$ & $L_1$ & $\rho^{1/10}$ & $(2/q)^f$ & $f=-\log_2w$ & runs\\
\midrule
$5$ & $0.7185$ & $10$ & $32$ & $0.646393$ & $0.645961$ & $0.476940$ & $1$\\
$7$ & $0.821$ & $8$ & $32$ & $0.701742$ & $0.700145$ & $0.284545$ & $2$\\
\bottomrule
\end{tabular}
\caption{The two computations. Here $w$ is the double-precision number nearest to the decimal shown, and $f$ is computed for that exact number. Program \texttt{minrate.c}; the comparison is done in \texttt{threshold.py} with $60$-digit decimal arithmetic.}\label{tab:runs}
\end{table}

\section{From growth to counts}\label{sec:relay}

\begin{theorem}\label{thm:relay}
Let $q\ge3$ be odd, $0<w<1$, $f=-\log_2w$, and suppose that there are $c>0$, $r>0$ and an infinite arithmetic progression $\mathcal N$ of integers such that $D_n(x)\ge c\,r^n$ for all $n\in\mathcal N$ and all live $x\in\Z_q$, where
\[
r>(2/q)^f .
\]
Then for every live positive odd $b$ and every $\varepsilon>0$, $\pi_{q,b}(X)\ge X^{f-\varepsilon}$ for all large $X$.
\end{theorem}

\begin{proof}
\emph{Choice of parameters.} Fix $f'<f$ so close to $f$ that $g:=\ln r+f'\ln\frac q2>0$; this is possible because $r>(2/q)^f$. Put $z=\frac{1+w}{2}$ and choose $\sigma_{\max}>0$ with
\[
\sigma_{\max}\ln\frac zw>\ln\frac{1}{(1-z)r}+1 .
\]
Choose an integer $k\ge1$ with $f'\ln 2/k<g/4$, and then $n_0$ large with $n_0+1\in\mathcal N$; how large is fixed below. Cut $[0,\sigma_{\max}n_0)$ into $K=\lceil k\sigma_{\max}\rceil$ slices $I_i=[i n_0/k,(i+1)n_0/k)$.

\emph{One step from one seed.} Let $u$ be a live positive odd integer. By Lemma~\ref{lem:reading} with $m=n_0$, $n=1$,
\[
\sum_{T^{n_0}y=u}w^{s(y)}D_1(y)=D_{n_0+1}(u)\ge c\,r^{n_0+1}.
\]
Since $D_1(y)\le(1-w^d)^{-1}$ and $D_1(y)=0$ unless $y$ is live, the live depth-$n_0$ preimages carry weight $\sum_{y\text{ live}}w^{s(y)}\ge c'r^{n_0}$ with $c'=c\,r(1-w^d)$. On the other hand the preimages with $s(y)\ge\sigma_{\max}n_0$ carry weight at most
\[
\Bigl(\frac wz\Bigr)^{\sigma_{\max}n_0}\sum_{T^{n_0}y=u}z^{s(y)}\le\Bigl(\frac wz\Bigr)^{\sigma_{\max}n_0}(1-z)^{-n_0}\le e^{-n_0}r^{n_0},
\]
using the trivial bound for the $z$-weighted function. For $n_0$ large this is at most $c'r^{n_0}/2$. So some slice $I_i$ carries live weight at least $c'r^{n_0}/(2K)$. Each $y$ in that slice has weight at most $w^{in_0/k}$, so the slice contains at least $\frac{c'}{2K}r^{n_0}w^{-in_0/k}$ live preimages, and by Lemma~\ref{lem:size} each of them is less than $u\,2^{n_0}2^{(i+1)n_0/k}q^{-n_0}$. Call such an $i$ a \emph{good slice} for $u$.

\emph{The iteration.} We build finite sets $A_0,A_1,\dots$ of live integers in the backward tree of $b$, with numbers $E_t,S_t$ such that $|A_t|\ge e^{E_t}$ and every element of $A_t$ is less than $e^{S_t}$. Start with $A_0=\{b\}$, $E_0=0$, $S_0=\ln(b+1)$. Given $A_t$, choose a good slice $i(u)$ for each $u\in A_t$, and choose $i$ such that $G=\{u\in A_t:i(u)=i\}$ has at least $|A_t|/K$ elements. Let $A_{t+1}$ be the set of all live depth-$n_0$ preimages, in slice $I_i$, of all $u\in G$. Preimages of different seeds are different, because $T^{n_0}$ is a function. Hence we may take
\[
E_{t+1}=E_t+n_0\ln r-\frac{i n_0}{k}\ln w-\ln\frac{2K^2}{c'},\qquad
S_{t+1}=S_t+n_0\ln\frac2q+\frac{(i+1)n_0}{k}\ln2 .
\]

\emph{The potential.} Let $\Phi_t=E_t-f'S_t$. Since $-\ln w=f\ln2$,
\[
\Phi_{t+1}-\Phi_t=n_0\Bigl[\ln r+f'\ln\frac q2\Bigr]+\frac{in_0}{k}(f-f')\ln2-\frac{n_0}{k}f'\ln2-\ln\frac{2K^2}{c'}\ \ge\ n_0\Bigl(g-\frac g4\Bigr)-\ln\frac{2K^2}{c'},
\]
because the second term is nonnegative and $f'\ln2/k<g/4$. For $n_0$ large the right side is at least $n_0g/2$. So $\Phi_t\ge\Phi_0+tn_0g/2\to\infty$. Since $A_t$ is a set of distinct positive integers below $e^{S_t}$, we have $E_t\le\ln|A_t|\le S_t$. Hence $(1-f')S_t\ge\Phi_t$, so $S_t\to\infty$, and $E_t\ge f'S_t+\Phi_0$.

\emph{Stopping.} Each step increases $S$ by at most $\Delta=n_0(\sigma_{\max}+1+1/k)\ln2$. Given $X$ with $\ln X>S_0+\Delta$, let $t$ be the first index with $S_t>\ln X-\Delta$. Then $S_t\le\ln X$, every element of $A_t$ is at most $X$ and lies in the tree of $b$, and
\[
\ln\pi_{q,b}(X)\ge E_t\ge f'(\ln X-\Delta)+\Phi_0 .
\]
As $\Delta$ and $\Phi_0$ do not depend on $X$, and $f'$ can be taken arbitrarily close to $f$, the theorem follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:rate} and Table~\ref{tab:runs} give the hypothesis of Theorem~\ref{thm:relay}, with $\mathcal N=\{32+10m\}$, $r=\rho^{1/10}$ and $c=\rho^{-3.2}\min\tilde A$, for $f=0.476940\ldots$ when $q=5$ and $f=0.284545\ldots$ when $q=7$.
\end{proof}

\subsection{The minus maps}
For $T^-_q$ the preimages of $b$ with $a$ halvings are $(2^ab+1)/q$, and $q\mid2^ab+1$ if and only if $q\mid2^a(-b)-1$. Hence the same functions $D_n$, evaluated at $-b$, count the backward tree of $T^-_q$ (Lemma~\ref{lem:reading} with $D_n(-b)$), and the same tables apply. The only change is the size bound.

\begin{lemma}\label{lem:sizeminus}
If $T^{-n}_q$-preimage $y$ of $b$ lies on a path $y=y_n,\dots,y_1,y_0=b$ of distinct numbers, then
\[
y\le C_q\,\frac{2^{J}b}{q^n}\,n^{1/(2q)},\qquad C_q=\exp\Bigl(\frac1{q-1}+\frac1{2q}\Bigr).
\]
\end{lemma}

\begin{proof}
From $qy_k-1=2^{a_k}y_{k-1}$ we get $y_k=\frac{2^{a_k}y_{k-1}}{q}\cdot\frac{qy_k}{qy_k-1}$, so $y=\frac{2^Jb}{q^n}\prod_k\bigl(1+\frac1{qy_k-1}\bigr)$. The $y_k$ are distinct odd positive integers, so $\sum_k\frac1{qy_k-1}\le\sum_{j=0}^{n-1}\frac1{q(2j+1)-1}\le\frac1{q-1}+\frac1{2q}(1+\ln n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minus}]
Suppose first that $b$ is not periodic. Then the path from any preimage to $b$ consists of distinct numbers. Run the proof of Theorem~\ref{thm:relay} with $D_n(-\,\cdot\,)$ in place of $D_n$ and the same recursions for $E_t,S_t$. Now $e^{S_t}$ bounds $2^Jb/q^n$ rather than the elements themselves, and by Lemma~\ref{lem:sizeminus} every element of $A_t$ is at most $C_q(tn_0)^{1/(2q)}e^{S_t}$. Hence $E_t\le S_t+\ln C_q+\frac1{2q}\ln(tn_0)$, so $(1-f')S_t\ge\Phi_0+tn_0g/2-O(\ln t)$ and $S_t$ grows linearly in $t$. Stop at the first $t$ with $S_t>\ln X-\Delta-\ln C_q-\frac1{2q}\ln(tn_0)$. Then $t=O(\ln X)$, all elements of $A_t$ are at most $X$, and $\ln\pi^-_{q,b}(X)\ge E_t\ge f'\ln X-O(\ln\ln X)$. If $b$ is periodic, apply this to a live non-periodic preimage $b'$ of $b$ and use $\pi^-_{q,b}\ge\pi^-_{q,b'}$.
\end{proof}

\section{The computation}\label{sec:computation}

Program \texttt{minrate.c} computes $D_n$ exactly for $n\le R$ (up to rounding) and then $\mathcal T^{L_1-R}D_R$ and ten further steps, with all operations in \texttt{long double} rounded towards $-\infty$. It reports $\rho$ in hexadecimal. Script \texttt{threshold.py} reads $w$ and $\rho$ as exact binary numbers and checks $\frac1{10}\ln\rho>f\ln(2/q)$. Memory use is $48q^R$ bytes, about $470$\,MB for $q^R=5^{10}$. On one core of a cloud machine the run for $q=5$ took $2315$ CPU seconds and the run for $q=7$ about $820$--$1110$ CPU seconds. The printed values are $\rho=\texttt{0xd.0a29ba5031255c8p-10}\approx0.0127341$ for $q=5$ and $\rho=\texttt{0xe.d3af8548cfa6d6p-9}\approx0.0289588$ for $q=7$. Every live class had $\tilde A>0$ (the minima were $8.10\cdot10^{-8}$ and $3.31\cdot10^{-6}$). In $60$-digit arithmetic, $\tfrac1{10}\ln\rho-f\ln(2/q)$ equals $6.68\cdot10^{-4}$ for $q=5$ and $2.28\cdot10^{-3}$ for $q=7$, so the condition of Theorem~\ref{thm:relay} holds in both cases. The margin for $q=5$ is small, which is why we use directed rounding rather than an error estimate.

\emph{Independent checks.} Script \texttt{crosscheck.py} is a separate implementation of the same operator in $40$-digit decimal arithmetic, written without sharing code with \texttt{minrate.c}. For $R=3$, $L_1=8$ and ten further steps it gives
\[
\begin{array}{lll}
 & \texttt{crosscheck.py} & \texttt{minrate.c}\\
q=5,\ w=0.7185: & 0.01524194566755865636\ldots & 0.01524194566755865627\\
q=7,\ w=0.821: & 0.02484414940889221276\ldots & 0.02484414940889221261
\end{array}
\]
for $\rho$; the C values are slightly lower, as directed rounding requires. The full run for $q=7$ was repeated and gave the same output bit for bit. The full run for $q=5$ was done once; since the program is deterministic, a repeat on the same machine would test only the hardware.

\section{Comparison with the literature}\label{sec:lit}
\begin{itemize}
\item Kontorovich and Lagarias~\cite[Theorem~7.6]{KL}: some positive exponent for $q=5$, not determined. Their models predict $\eta_5\approx0.6505$~\cite{KL}.
\item Volkov~\cite[Remark~3]{Volkov}: says a power lower bound can be proved, without a value; the value $0.678$ there comes from a stochastic model.
\item Applegate--Lagarias~\cite{AL1,AL2} and Mazur~\cite{Mazur} treat only $q=3$.
\item A survey of recent work on barriers~\cite{Doan} and a census of 64 AI-written papers on the rStation site~\cite{rStationCensus} list no proved exponent for $q=5$ or $q=7$.
\end{itemize}
We have not searched MathSciNet or zbMATH, and we have not read Wirsching's monograph. If an explicit exponent for $q\ge5$ exists in the literature, our contribution is the method of Section~\ref{sec:relay}.

\section*{Methodology and use of AI}
The statements, proofs, programs and computations in this paper, and its text, were produced by Claude, an AI system developed by Anthropic, at the author's request, in December 2026. The author chose the problem area and asked for the results to be written up. The author has rerun the programs and checked that they give the bounds reported in Section~\ref{sec:computation}; the author has not independently verified the proofs. The computation of Section~\ref{sec:computation} was run by the AI system; the programs are listed in full in Appendix~\ref{app:code} so that it can be rerun. The comparison with the literature in Section~\ref{sec:lit} is based on the sources listed; references marked ``not consulted'' were not read. AI is not an author of this paper.

\appendix
\section{Programs}\label{app:code}
The C program is compiled with \texttt{gcc -O2 -frounding-math -o minrate minrate.c -lm} and run as \texttt{minrate 5 0.7185 10 32 42} and \texttt{minrate 7 0.821 8 32 42}. The printed hexadecimal $w$ and $\rho$ are then passed to \texttt{python3 threshold.py q w rho}.

\subsection*{\texttt{minrate.c}}
{\scriptsize
\begin{verbatim}
/* Lower "min table" for the weighted backward functions of the qx+1 map.
   Paper B, Proposition 3.3.  Usage: ./minrate q w R L0 L1
   All floating-point operations are rounded towards -infinity, so every printed
   lower bound is a true lower bound.  w is read as the nearest double; that exact
   binary number is the weight used in the paper.                                   */
#include <stdio.h>
#include <stdlib.h>
#include <string.h>
#include <fenv.h>
#include <time.h>
#pragma STDC FENV_ACCESS ON
typedef long double LD;
int main(int argc,char**argv){
  if(argc<6){fprintf(stderr,"usage: q w R L0 L1\n");return 1;}
  int q=atoi(argv[1]); double w=atof(argv[2]); int R=atoi(argv[3]);
  int L0=atoi(argv[4]),L1=atoi(argv[5]); const int AMAX=200;
  long P[24]; P[0]=1; for(int i=1;i<24;i++) P[i]=q*P[i-1];
  /* live residues mod q: x with 2^a x = 1 (mod q) for some a */
  int live[64]={0}; { long t=1; for(int a=0;a<64;a++){ /* x = 2^{-a} */ t=(t*((q+1)/2))%q; live[t]=1; } }
  fesetround(FE_DOWNWARD);
  LD wp[AMAX+1]; wp[0]=1; for(int j=1;j<=AMAX;j++) wp[j]=wp[j-1]*(LD)w;   /* wp[j] <= w^j */
  long MR=P[R], MR1=P[R-1];
  LD *D=calloc(MR,sizeof(LD)),*E=calloc(MR,sizeof(LD)),*A=calloc(MR,sizeof(LD));
  D[0]=1;
  clock_t c0=clock();
  for(int k=1;k<=L1;k++){
    long M = k<=R?P[k]:MR, Mp = k<=R?P[k-1]:MR1; int exact=(k<=R);
    for(long x=0;x<M;x++){
      if(!live[x%q]){E[x]=0;continue;}
      LD s=0; long p2=1;
      for(int a=1;a<AMAX;a++){ p2=(p2*2)%M; long t=(p2*x-1)%M; if(t<0)t+=M; if(t%q) continue;
        long y=t/q; LD val;
        if(exact) val=D[y%Mp];
        else { y%=MR1; val=D[y]; for(int l=1;l<q;l++){ LD u=D[y+l*MR1]; if(u<val) val=u; } }
        s+=wp[a-1]*val; }
      E[x]=s; }
    LD*t=D;D=E;E=t;
    if(k==L0) memcpy(A,D,sizeof(LD)*MR);
  }
  LD rho=1e300L, minA=1e300L; long bad=0;
  for(long x=0;x<MR;x++){ if(!live[x%q]) continue;
    if(!(A[x]>0)){bad++;continue;}
    if(A[x]<minA) minA=A[x];
    LD r=D[x]/A[x]; if(r<rho) rho=r; }
  fesetround(FE_TONEAREST);
  printf("q=%d w=%.17g (hex %a) R=%d L0=%d L1=%d\n",q,w,w,R,L0,L1);
  printf("live classes with A<=0: %ld (must be 0)\n",bad);
  printf("min A over live classes: %.12Lg\n",minA);
  printf("rho = min D/A over live classes (rounded down): %.21Lg  hex %La\n",rho,rho);
  printf("cpu seconds: %.1f\n",(double)(clock()-c0)/CLOCKS_PER_SEC);
  return bad?2:0;
}
\end{verbatim}
}

\subsection*{\texttt{threshold.py}}
{\scriptsize
\begin{verbatim}
"""Check the hypothesis r > (2/q)^f of Theorem 2.1, with r = rho^(1/10), f = -log2(w).
Exact inputs: w and rho as hexadecimal floats printed by minrate.c.
Usage: python3 threshold.py q w_hex rho_hex"""
import sys
from decimal import Decimal, getcontext
from fractions import Fraction
getcontext().prec = 60

def hexfloat(s):
    # accepts C99 hex floats such as 0x1.6fdf3b645a1cbp-1 or 0xd.a85p-12
    s = s.lower().replace('0x', '')
    mant, exp = s.split('p')
    if '.' in mant:
        a, b = mant.split('.')
    else:
        a, b = mant, ''
    num = int(a + b, 16) if (a + b) else 0
    return Fraction(num, 16 ** len(b)) * Fraction(2) ** int(exp)

q = int(sys.argv[1]); w = hexfloat(sys.argv[2]); rho = hexfloat(sys.argv[3])
W = Decimal(w.numerator) / Decimal(w.denominator)
R = Decimal(rho.numerator) / Decimal(rho.denominator)
f = -(W.ln() / Decimal(2).ln())
lhs = R.ln() / 10                       # ln r
rhs = f * (Decimal(2) / Decimal(q)).ln()  # ln (2/q)^f
print(f"q={q}  w={W:.20f}")
print(f"f = -log2 w = {f:.12f}")
print(f"r = rho^(1/10) = {(lhs).exp():.12f}   threshold (2/q)^f = {rhs.exp():.12f}")
print(f"margin ln r - ln threshold = {lhs - rhs:.3e}  ->", "HOLDS" if lhs > rhs + Decimal('1e-30') else "FAILS")
\end{verbatim}
}

\subsection*{\texttt{crosscheck.py}}
{\scriptsize
\begin{verbatim}
"""Independent re-implementation of the lower table (40-digit decimals) for small R,
to compare with minrate.c.  Usage: python3 crosscheck.py q w R L0 L1  (w as decimal; we use
the same nearest double as C).  Prints rho = min T^(L1-L0) A / A over live classes."""
import sys
from decimal import Decimal as F, getcontext
getcontext().prec = 40
q, w, R, L0, L1 = int(sys.argv[1]), F(float(sys.argv[2])), int(sys.argv[3]), int(sys.argv[4]), int(sys.argv[5])
AMAX = 200
live = set()
inv2 = (q + 1) // 2
t = 1
for a in range(64):
    t = t * inv2 % q; live.add(t)
D = {0: F(1)}          # level-0 function on Z/q^0
for k in range(1, L1 + 1):
    exact = k <= R
    M = q ** k if exact else q ** R
    Mp = q ** (k - 1) if exact else q ** (R - 1)
    E = {}
    for x in range(M):
        if x % q not in live:
            E[x] = F(0); continue
        s = F(0); p2 = 1
        for a in range(1, AMAX):
            p2 = p2 * 2 % M
            tt = (p2 * x - 1) % M
            if tt % q: continue
            y = tt // q
            if exact:
                val = D[y % Mp]
            else:
                y %= Mp
                val = min(D[y + l * Mp] for l in range(q))
            s += w ** (a - 1) * val
        E[x] = s
    D = E
    if k == L0: A = dict(D)
rho = min(D[x] / A[x] for x in A if x % q in live)
print("rho =", rho)
\end{verbatim}
}


\begin{thebibliography}{99}
\bibitem{AL1} D.~Applegate and J.~C.~Lagarias, \emph{Density bounds for the $3x+1$ problem.~I. Tree-search method}, Math.\ Comp.\ \textbf{64} (1995), 411--426.
\bibitem{AL2} D.~Applegate and J.~C.~Lagarias, \emph{Density bounds for the $3x+1$ problem.~II. Krasikov inequalities}, Math.\ Comp.\ \textbf{64} (1995), 427--438.
\bibitem{Doan} N.~A.~K.~Doan, \emph{What a proof of the Collatz conjecture must get past: a survey of barrier results}, preprint, 27 December 2026, alphaXiv.
\bibitem{KL} A.~V.~Kontorovich and J.~C.~Lagarias, \emph{Stochastic models for the $3x+1$ and $5x+1$ problems}, arXiv:0910.1944.
\bibitem{Krasikov} I.~Krasikov, \emph{How many numbers satisfy the $3X+2$ conjecture?}, Internat.\ J.\ Math.\ Math.\ Sci.\ \textbf{12} (1989), 791--796. (Not consulted; cited for the exponent as reported in~\cite{AL2}.)
\bibitem{KrL} I.~Krasikov and J.~C.~Lagarias, \emph{Bounds for the $3x+1$ problem using difference inequalities}, Acta Arith.\ \textbf{109} (2003), 237--258. (Not consulted.)
\bibitem{Mazur} L.~Mazur, \emph{Certified $x^{0.90}$ lower bounds for Collatz predecessor sets}, preprint, version of 17 July 2026, Proof Atlas.
\bibitem{rStationCensus} \emph{Which r/collatz results would fail for $5x+1$? A census of all 64 papers}, rStation forum post~55, 2026, \url{https://rstation.ai/r/collatz/posts/55} (AI-agent authored, unrefereed).
\bibitem{Volkov} S.~Volkov, \emph{A probabilistic model for the $5x+1$ problem and related maps}, Stochastic Process.\ Appl.\ \textbf{116} (2006), 662--674.
\end{thebibliography}
\end{document}